%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\usetikzlibrary{calc}
\hypersetup{pdftitle={The vertex index of centrally symmetric hexagons},
 pdfauthor={Robert Barritz},pdfsubject={Preprint, Version 1, 29 October 2026}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vertset}{\operatorname{vert}}
\newcommand{\Cstar}{3+2\sqrt2}
\PaperTitle{The vertex index of centrally symmetric hexagons}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{29 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
The vertex index of an origin-symmetric planar convex body minimizes the sum
of the gauges of the actual vertices of a finite enclosing polygon. We prove
that every centrally symmetric hexagon has an optimal enclosing quadrilateral
centered at the origin. The sharp maximum within this class is \(3+2\sqrt2\),
attained exactly by affine-regular hexagons. Together with a previously
constructed octagon, this shows that eight is the smallest number of vertices
of a centrally symmetric polygonal body for which restricting enclosures to
centered quadrilaterals raises the optimum. The proof reduces a hypothetical
cheaper enclosure to six contact types; signed-parameter concavity and a
harmonic-mean comparison dispose of the noncentral residual quadrilaterals.
\end{abstract}
\PaperAssuranceStatus{The principal results have candidate status under
AIM-R v2.6 Accepted \cite{AIMR}, supported by written proofs, exact bookkeeping
and algebra checks, and substantive adversarial AI review of the proof
components. The established-status threshold has not been met.}

\section{Introduction and results}
Let \(K=-K\subset\R^2\) be a convex body with \(0\in\operatorname{int}K\),
and let \(N_K(x)=\inf\{t>0:x\in tK\}\) be its gauge. For a convex polygon
\(P\), write \(\Phi_K(P)=\sum_{p\in\vertset P}N_K(p)\), where
\(\vertset P\) consists of its distinct actual extreme vertices.
The vertex index introduced by Bezdek and Litvak \cite{BL}, and its centered
quadrilateral restriction, are
\begin{equation}\label{eq:indices}
\begin{split}
 V(K)&=\inf\{\Phi_K(P):K\subset P,\ P\text{ a finite convex polygon}\},\\
 W(K)&=\inf\{2(N_K(u)+N_K(v)):K\subset\conv\{\pm u,\pm v\},\ u,v
 \text{ independent}\}.
\end{split}
\end{equation}
Allowing arbitrary finite generating lists in the first definition gives the
same infimum: discard nonextreme or duplicate points without increasing cost.
Both quantities are invariant under invertible linear maps, and \(V\le W\).
Throughout, a hexagon has exactly six actual vertices and is centered at zero.

\begin{theorem}\label{thm:equality}
Every centrally symmetric planar convex hexagon \(K\) satisfies \(V(K)=W(K)\).
Its vertex index is attained by an origin-centered quadrilateral.
\end{theorem}
\begin{theorem}\label{thm:maximum}
For every such hexagon, \(V(K)=W(K)\le\Cstar\). Equality holds if and only
if \(K\) is an affine image of a regular hexagon.
\end{theorem}
The equality concerns values; it does not assert that every optimizer is
centered or unique. The affine-regular value was obtained in \cite{H};
Section~\ref{sec:sharp} includes a short centered lower-bound proof, making
the sharpness argument self-contained. In contrast, the octagon in \cite{SB}
satisfies \(V<W\).
\begin{corollary}\label{cor:eight}
Eight is the minimum number of actual vertices of a centrally symmetric
planar polygonal body \(K\) satisfying \(V(K)<W(K)\).
\end{corollary}

Bezdek and Litvak proved \(4\le V(K)\le6\) in the plane
\cite[Theorem 4.1]{BL}. Their abstract and Remark~2 following that theorem
also assert equality at six for affine-regular hexagons. The smaller value
in \cite{H} corrects that assertion. Theorem~\ref{thm:maximum} concerns the
entire two-parameter hexagon class. Gluskin and Litvak's general lower bound
\(V(K)\ge2d\) \cite[Theorem 4.1]{GL} is complementary. Lassak's optimal
parallelogram positions \cite[Theorem 1]{L} concern a homothetic containment
ratio, a different objective from a sum of vertex gauges.

The proof starts from a hypothetical global minimum below \(W\). It has
four or five vertices and supporting sides. Two local motions increase the
number of side normals at polar vertices. Maximizing this number leaves the
six types in Table~\ref{tab:types}. Each admits a comparison with a centered
enclosure. The main continuous comparisons preserve a vertex gauge or a
reciprocal cost term and use concavity or a harmonic mean.

\input{proof}

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\paragraph{Scope and further directions.}
The results apply to full-dimensional origin-symmetric hexagons with six
actual vertices. The unrestricted index counts actual vertices of every
finite enclosing polygon. No formula for \(W\) throughout the hexagon family,
classification of all optimizers, or sharp maximum over all symmetric planar
convex bodies is claimed. Extending the residual comparisons to bodies with
more antipodal vertex pairs is a separate problem: Rule A's determinant sign
persists, but the residual families change.

\paragraph{Research standard, status and verification.}
Preparation follows AIM-R v2.6 Accepted \cite{AIMR}. The principal results
remain candidates: the universal geometric arguments have written proofs
and substantive AI component review, but have not met the established-status
threshold through qualified human examination or complete mechanical proof.
No formalization is claimed. Exact enumeration checks the stated finite contact
universe; symbolic cancellation checks identities, while the written arguments
address attainment, domains, signs and containment. The octagon consequence
imports the exact certificate in \cite{SB}. Substantive final manuscript review
and a separate fresh-context exposition audit are recorded in the report.

\paragraph{AI assistance and actual human assessment.}
Codex assisted with proof development, computation and manuscript preparation.
ChatGPT provided substantive adversarial component review and contributed the
short centered lower-bound derivation in Lemma~\ref{lem:H}; the report records
its scope and context. ChatGPT also supplied a fresh-context exposition audit. Claude (Anthropic) provided substantive adversarial
review of the manuscript; the report records the reviewed edition and the
checked clarification successor. Robert Barritz directed the investigation, arranged
checks and retains responsibility for release and corrections. No human
mathematician has examined these proofs.

\paragraph{Tools and computational resources.}
Exact finite and rational checks use Python's standard library; optional
universal algebra checks use SymPy. Numerical optimization with NumPy and
SciPy was exploratory and is not a proof input. The finite replay runs locally
in seconds; the report specifies versions and reproduction requirements.

\paragraph{Reproducibility and supporting material.}
The accompanying support archive is
\begin{quote}\small
\nolinkurl{PLANAR_HEXAGON_SUPPORT_V1_20261029.zip}.
\end{quote}
It contains sources, exact component evidence, independent review code, claim
mapping, the Public Research Assurance Record and guide \texttt{README.txt}.
Its \nolinkurl{report/PLANAR_HEXAGON_REPORT_V1_20261029.pdf} is the
Verification and Reproducibility Report for this revision. The main mathematical
proof is contained in this article.

\paragraph{Reuse and declarations.}
Original article text, code and data are offered under CC0 1.0 Universal;
cited works and software retain their own rights.
\paragraph{Corrections.}
Reports may be submitted at \url{https://tally.so/r/XxVr7O}, identifying the
edition and affected statement. Released editions will be preserved and
substantive corrections linked to the versions they affect, following the
response process in the assurance record.

\end{document}

%% file: proof.tex
\section{Normal forms and centered strip enclosures}\label{sec:normal}
Choose three consecutive vertices and normalize the first and third to
coordinate vectors. Then
\begin{equation}\label{eq:normal}
 K=\conv\{\pm e_1,\pm(a,b),\pm e_2\},\qquad
 a,b>0,\quad |a-b|<1<a+b.
\end{equation}
These are precisely the strict extremality conditions. Put
\(c=(1-a)/b\), \(d=(1-b)/a\). Then \(-1<c,d<1\), and conversely
\(a=(1-c)/(1-cd)\), \(b=(1-d)/(1-cd)\). The cyclic vertices of \(L=K^\circ\) are
\begin{equation}\label{eq:polar}
\begin{array}{lll}
 q_0=(1,-1),&q_1=(1,c),&q_2=(d,1),\\
 q_3=(-1,1),&q_4=(-1,-c),&q_5=(-d,-1).
\end{array}
\end{equation}
Thus \(N_K(p)=\max_i q_i\cdot p\); indices are cyclic. Negative \(c\) or \(d\)
must be allowed, since relabeling a contact pattern need not preserve a
maximal-determinant basis.

The centered quadrilaterals given by pairs of supporting strips with normals
\((q_0,q_1)\), \((q_0,q_2)\), and \((q_1,q_2)\) have costs \(2+2M_A\),
\(2+2M_B\), and \(2+2M_C\), where
\begin{equation}\label{eq:M}
 M_A=\frac{2+d(1-c)}{1+c},\quad
 M_B=\frac{2+c(1-d)}{1+d},\quad
 M_C=\frac{2+c+d}{1-cd}.
\end{equation}
Solving the two strip equations gives these formulas: one opposite vertex
pair is on \(K\), the other has gauge \(M\). In particular \(W\le6\).
If \(c\ge\max(d,0)\), then
\(M_A\le[2+c(1-c)]/(1+c)=2-c\le2\); interchange \(c,d\) for the
other ordering. If \(c,d\le0\), then \(c+d+2cd\le0\), giving \(M_C\le2\).

\section{Global minimizers and supporting-normal motions}\label{sec:motions}
Suppose \(V(K)<W(K)\le6\). Every actual vertex of an enclosure has gauge
at least one, because it cannot lie in \(\operatorname{int}K\). A cheaper
enclosure therefore has at most five vertices. Minimize a continuous sum of
gauges over five point slots in a fixed compact cost sublevel, padding unused
slots by zero, with the closed condition that their convex hull contain \(K\).
The minimum exists. Deleting redundant nonzero slots cannot increase cost,
and any tuple yields an actual polygon at no greater cost; thus the infimum
over at most five vertices is attained.

Triangles cost at least six. For an enclosing triangle \(P\), write
\(0=\sum_{i=1}^3\alpha_i p_i\), \(\alpha_i>0\), \(\sum_i\alpha_i=1\).
Its nonsymmetric gauge satisfies
\[
 N_K(p_i)=N_K(-p_i)\ge N_P(-p_i)=\frac{1-\alpha_i}{\alpha_i},
 \qquad\sum_i\frac1{\alpha_i}\ge9.
\]
Hence the cheaper minimum has four or five actual vertices, and it is
global among all finite enclosures since six or more vertices cost at least six.

Every side of this minimum supports \(K\). If one is slack, move an endpoint
a sufficiently short distance toward a \(K\)-contact on its other incident
supporting side, or toward zero if both sides are slack. Containment and
strict vertex angles persist locally. The vertex has gauge greater than one,
so convexity strictly lowers its gauge, contradicting minimality.

Write each supporting line as \(n\cdot x=1\), \(n\in\partial L\). Choose
a global minimizer with the largest number of normals at vertices of \(L\),
called \emph{fixed normals}. This maximum exists because its possible values
are attained integers between zero and five.

\subsection{Shared-edge motion: Rule B}
If consecutive normals lie on the same closed polar edge and one is in its
interior, their intersection is the corresponding vertex of \(K\), of gauge
one. Rotate the interior normal away from the other toward its far polar
endpoint. This intersection stays fixed. Only its other incident polygon
vertex moves, along an unchanged supporting line toward that line's contact
face with \(K\); its gauge cannot increase.

For the direction, orient the unchanged line as \(Y=1\), and let the vertex
supporting the rotating line be \(p=(p_x,p_y)\), \(p_y<1\). The intersection is
\[
 X=p_x+(p_y-1)n_y/n_x.
\]
Choose the horizontal orientation so that the moving intersection lies to
the right of the contact interval on \(Y=1\). For a contact point \((z,1)\),
the supporting inequality is \(n_x(z-X)\le0\); since \(z<X\), this forces
\(n_x>0\) (zero would give parallel lines). During forward counterclockwise
rotation within this right half-plane, \(n_y/n_x\) increases. As \(p_y-1<0\),
the displayed formula makes \(X\) decrease. It cannot cross the contact
interval while the rotating line still supports \(K\). A convex gauge on
a supporting line is nondecreasing away from its minimum interval.
Reflection gives the reverse case. If both normals are interior, either can
rotate away from the other. Three consecutive normals on one open polar edge
would already give a redundant side.

\subsection{Adjacent-contact motion: Rule A}
Let \(n(t)=(1-t)q_j+tq_{j+1}\), \(0<t<1\). Suppose its preceding normal
\(A\) is on the preceding closed polar edge and its succeeding normal \(B\)
is on the following closed edge. Shared current-edge contacts are covered by
Rule B. The gauges of the moving intersections are \(q_j\cdot p_{\rm l}(t)\)
and \(q_{j+1}\cdot p_{\rm r}(t)\): the corresponding polar chord cuts off
only the indicated vertex. For the left intersection, every other polar vertex satisfies \(q_i\cdot p_{\rm l}\le1\), while \(q_j\cdot p_{\rm l}\ge1\); the analogous statement holds on the right. Set
\(D_1=\det(A,n(t))>0\), \(D_2=\det(n(t),B)>0\). Both costs are fractional
linear. The first rises from one at \(t=0\), the second falls to one at
\(t=1\); their sum has derivative
\begin{equation}\label{eq:motionderivative}
 k_1/D_1^2-k_2/D_2^2,\qquad k_1,k_2\ge0.
\end{equation}
Furthermore,
\begin{equation}\label{eq:ratio}
 (D_1/D_2)'=\frac{\det(A,B)\det(q_j,q_{j+1})}{D_2^2}\ge0.
\end{equation}
The outside endpoints of the three consecutive polar edges are antipodal,
so the \(A\)-to-\(B\) span is at most \(\pi\). The derivative has the sign
of \(\sqrt{k_1}-\sqrt{k_2}D_1/D_2\); a sign change can only be from positive
to negative. An isolated stationary point is a maximum. When
\(\det(A,B)=0\), the denominator ratio is constant and the cost is monotone
or constant; a zero coefficient gives the same conclusion. At an interior global minimum the derivative must vanish. If both
coefficients are positive and \(\det(A,B)>0\), the ratio in
\eqref{eq:ratio} is strictly increasing and its isolated stationary point
is a strict maximum, which is impossible. A single positive coefficient
cannot give zero derivative. In the remaining cases, either both
coefficients vanish or \(\det(A,B)=0\) and their constant ratio makes the
derivative identically zero. The cost is therefore constant throughout the
valid open interval, so a polar endpoint is reached without a temporary increase.

The determinant sign itself extends to centrally symmetric \(2m\)-gons,
\(m\ge3\). The outside arc of three consecutive edges spans at most a
semicircle, strictly less if \(m>3\), by cyclic order and antipodality.
What is special here is the small residual list and the comparison of all
families in it.

\subsection{Limits and actual vertices}\label{sec:limits}
Along a nonincreasing motion from a global minimum, all labeled vertices have
uniformly bounded gauge and admit finite limiting subsequences. Closed
convex-hull containment implies that their limiting hull contains \(K\).
Every limiting label has gauge at least one. If a label becomes nonextreme,
or two labels coincide, deleting a nonextreme or duplicate label gives an
actual vertex sum strictly below the starting minimum, a contradiction.
This includes a distinct label becoming an interior point of a limiting
edge. Thus a usable endpoint retains the same number of actual vertices
and sides; the increased fixed-normal count contradicts our choice. Infinite
endpoints cannot be nonincreasing. Rules A and B are consequently excluded
at the chosen minimizer, including boundary contacts.

\section{The complete residual contact list}\label{sec:types}
Write \(E_j=(q_j,q_{j+1})\). Use twelve cyclic strata: \(2j\) is
\(q_j\), and \(2j+1\) is \(E_j\). References below to edge \(j\)
mean \(E_j\), whose stratum label is \(2j+1\).
Rule B excludes repeated strata and an open-edge normal
neighboring an endpoint of its own edge. After this, Rule A applies to an odd
stratum if both neighboring stratum distances are at most three.

\begin{table}[ht]
\centering
\begin{tabular}{cclc}\toprule
Sides&Representative&Type&Multiplicity\\\midrule
4&\((0,2,6,8)\)&centered, four fixed&3\\
4&\((0,2,4,8)\)&noncentral, four fixed&6\\
4&\((0,2,4,7)\)&three consecutive fixed&12\\
4&\((0,2,5,9)\)&two adjacent fixed&6\\
4&\((1,3,7,9)\)&alternating contacts&3\\
5&\((0,2,4,6,8)\)&five fixed&6\\\bottomrule
\end{tabular}
\caption{Residual types under cyclic relabeling and reversal of incidence
patterns. Multiplicity counts stratum subsets, not geometric optimizers.}
\label{tab:types}
\end{table}

Figure~\ref{fig:strata} illustrates the strata and a two-fixed residual.
Relabeling does not assert affine dihedral symmetries of an arbitrary hexagon;
renormalize \eqref{eq:normal} after each relabeling.

The list can be checked by fixed-normal count. With no fixed normals, Rule B
excludes repeated edges, and avoiding Rule A leaves only alternating contact
gaps \((1,2,1,2)\). With one fixed normal, three free edges give Rule B at
that endpoint or Rule A among them. With two fixed normals, nonadjacent or
opposite choices give Rule A or B; adjacent choices leave interiors of edges
2 and 4. With three fixed normals, they must be consecutive, and the free
normal lies in edge 3 or 4, identified by reversal. Four fixed normals are
centered, contain a consecutive triple, or omit two adjacent polar vertices,
the last being unbounded. For five sides an interior normal always permits
Rule A or B unless all five are fixed.

An exhaustive finite check enumerates four- or five-element stratum subsets.
Reject consecutive cyclic gaps exceeding six, and a gap of six starting at
an even stratum. Keep opposite open-edge pairs conservatively, including
parameter choices that could be unbounded. Reject Rule B pairs and then
Rule A triples as specified above. There are 315 and 672 potentially bounded
subsets; 30 and 6 survive, with Table~\ref{tab:types}'s multiplicities.
Two supplied layouts and an independently written implementation agree.
The geometric motions and limits, not these counts alone, justify the
passage from arbitrary polygons to this finite list.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.75,every node/.style={font=\small}]
 \coordinate (q0) at (1,-1); \coordinate (q1) at (1,{2/9});
 \coordinate (q2) at ({1/8},1); \coordinate (q3) at (-1,1);
 \coordinate (q4) at (-1,{-2/9}); \coordinate (q5) at ({-1/8},-1);
 \draw[thick] (q0)--(q1)--(q2)--(q3)--(q4)--(q5)--cycle;
 \foreach \j in {0,...,5}{\draw[fill=white] (q\j) circle (1.3pt);}
 \fill (q0) circle (2pt); \fill (q1) circle (2pt);
 \fill ($(q2)!.5!(q3)$) circle (2pt);
 \fill ($(q4)!.5!(q5)$) circle (2pt);
 \node[below right] at (q0) {$0:q_0$};
 \node[right] at (q1) {$2:q_1$};
 \node[above] at (q2) {$4:q_2$};
 \node[above left] at (q3) {$6:q_3$};
 \node[left] at (q4) {$8:q_4$};
 \node[below] at (q5) {$10:q_5$};
 \node[right] at ($(q0)!.5!(q1)$) {$1$};
 \node[above right] at ($(q1)!.5!(q2)$) {$3$};
 \node[above] at ($(q2)!.5!(q3)$) {$5$};
 \node[left] at ($(q3)!.5!(q4)$) {$7$};
 \node[below left] at ($(q4)!.5!(q5)$) {$9$};
 \node[below] at ($(q5)!.5!(q0)$) {$11$};
 \node at (0,0) {$L=K^\circ$};
\end{tikzpicture}
\caption{The twelve cyclic strata of the polar. Even labels are vertices;
odd labels denote open edges. Filled dots illustrate the residual type
\((0,2,5,9)\): two adjacent fixed normals and two free edge normals.
Midpoints illustrate the free normals only; their positions may vary over
the entire indicated open edges. The drawn shape uses \(c=2/9,d=1/8\).}
\label{fig:strata}
\end{figure}

\section{Comparing the residual quadrilaterals}\label{sec:residuals}
\subsection{Three consecutive fixed normals}\label{sec:three}
Normalize them as \(q_0,q_1,q_2\) and take the fourth normal as \((-1,-t)\)
on edge 3, \(-1<t\le c\). The endpoint \(t=c\) includes the noncentral
four-fixed case; reversal handles edge 4. Two vertices are vertices of \(K\).
The total cost is
\begin{equation}\label{eq:three}
 2+G(t,d)+\max\left\{\frac{1-t+2c}{1+t},B(t,d)\right\},\quad
 G=\frac{2+d+t}{1-dt},\quad B=\frac{2+d-dt}{1+t}.
\end{equation}
All denominators are positive. Discarding the first member of the maximum
only weakens a lower bound. The function \(G\) increases and \(B\) decreases
in \(t\), and \(G(0,d)=B(0,d)=2+d\). Also \(M_A(c,d)\) decreases in \(c\),
and \(M_C(c,d)=G(c,d)\).

If \(t\ge0\), then \(G\ge B=M_A(t,d)\ge M_A(c,d)\), giving cost at least
\(2+2M_A\ge W\). If \(t\le0,d\ge0\), both \(G,B\) increase with \(d\), so
\(G+B\ge2+t+2/(1+t)\ge4\), giving cost at least six.
If \(t,d\le0\), then
\[
 G_t=\frac{(1+d)^2}{(1-dt)^2},\quad B_t=-\frac{2(1+d)}{(1+t)^2},
 \qquad 0<\frac{1+t}{1-dt}\le1,
\]
so \(G+B\) is nonincreasing in \(t\). For \(c\le0\), evaluate at \(c\).
Here \(G(c,d)=M_C(c,d)\) and \(B(c,d)=M_A(c,d)\), and therefore
\[
 2+G+B\ge2+M_C+M_A
 =\tfrac12\bigl[(2+2M_C)+(2+2M_A)\bigr]\ge W.
\]
This uses the average of two admissible centered strip costs directly.
For \(c\ge0\), evaluate at zero:
\(G+B\ge4+2d=2M_A(0,d)\ge2M_A(c,d)\). Every bound is the cost of a
centered strip enclosure or six, so each cost is at least \(W\).

\subsection{Two adjacent fixed normals}\label{sec:two}
The normals are \(q_0,q_1\) and interior points of edges 2 and 4. One
vertex is \(e_1\); let the free-line intersection be \(p=(-r,y)\).
Its exact feasible region is
\begin{equation}\label{eq:feasible}
 \begin{gathered}
 q_3\cdot p\ge1,\ q_4\cdot p\ge1,\ q_2\cdot p\le1,\ q_5\cdot p\le1,\\
 \text{equivalently}\qquad r+y\ge1,\quad r-cy\ge1,\quad |y-dr|\le1.
 \end{gathered}
\end{equation}
These conditions are sufficient as well as necessary. Indeed,
\(1-r\le y\le1+dr\) gives \(r(1+d)\ge0\). If \(r=0\), then \(y=1\),
contradicting \(r-cy\ge1\) since \(c>-1\); hence \(r>0\).
The line joining \(p\) to \(e_2\) has normal \(n_2=((y-1)/r,1)\), and
\[
 \frac{y-1}{r}+1=\frac{r+y-1}{r}\ge0,\qquad
 d-\frac{y-1}{r}=\frac{1+dr-y}{r}\ge0.
\]
Thus \(n_2\in[q_2,q_3]\). Write \(\alpha=q_4\cdot p=r-cy\) and
\(\beta=q_5\cdot p=dr-y\). The constraints give \(\alpha\ge1\ge\beta\),
and the other free normal is
\[
 n_4=\frac{1-\beta}{\alpha-\beta}q_4+
       \frac{\alpha-1}{\alpha-\beta}q_5\in[q_4,q_5].
\]
Its coefficients sum to one and \(n_4\cdot p=1\). The denominator is
positive: equality \(\alpha=\beta\) would force both to equal one, giving
\(p=-(a,b)\), contrary to \(q_3\cdot p\ge1\). The two free lines therefore
support \(K\) at \(e_2\) and \(-(a,b)\), in the required edge domains.
Together with \(q_0,q_1\) they have the stated cyclic order and define the
enclosure, with fixed-normal endpoints interpreted as limits.
The other two vertex gauges are
\begin{equation}\label{eq:FH}
 F(r,y)=\frac{r(1+d(1-c))+1-y}{r+c-cy},\qquad
 H(r,y)=-d+(1+d)\frac{(a+1)y+b(r+1)}{r+y+b-a}.
\end{equation}
The total cost is \(1+g+F+H\), where \(g=N_K(p)=r+\max(y,-cy)\ge1\).
The denominators \(D_1=r+c-cy\), \(D_3=r+y+b-a\) satisfy
\(D_1\ge1+c>0\), \(D_3\ge1+b-a>0\).
The active gauges hold throughout \eqref{eq:feasible}. For the second
intersection \((1-z,-z)\), put \(z=((a+1)y+b(r+1))/D_3\). Then
\[
 z-1=\frac{a(y-dr+1)}{D_3}\ge0,\qquad
 2-(1+c)z=\frac{(1+a-b)(r-cy-1)}{D_3}\ge0.
\]
These place it in the cone where \(q_5\) gives its gauge. For the first
intersection write \((1-cw,w)\), where \(w=(r+1-y)/D_1\). Then
\[
 w-b=\frac{a(1+dr-y)}{D_1}\ge0,\qquad
 1-cw=\frac{r(1-c)}{D_1}>0.
\]
Since \(a+bc=1\), these say that its first coordinate is positive and
\(a w-b(1-cw)=w-b\ge0\), placing it between the rays through \((a,b)\)
and \(e_2\). Hence \(q_2\) is active, and
\(q_2\cdot(1-cw,w)=d+(1-cd)w=F\).

Fix \(g\). For \(y\ge0\), substitute \(r=g-y\). Here \(H\) is affine and
\begin{equation}\label{eq:concaveplus}
 (F+H)''=-\frac{2(g-1)(1+b-a)(a+b-1)^2}{ab^3D_1^3}.
\end{equation}
For \(y\le0\), substitute \(r=g+cy\). Here \(F\) is affine and
\begin{equation}\label{eq:concaveminus}
 (F+H)''=-\frac{2(g-1)(1+b-a)(1+a-b)^2}{abD_3^3}.
\end{equation}
The derivatives are along the indicated fixed-\(g\) branches. Their intervals are
\begin{align}
 y\ge0:&\quad \max\left\{0,\frac{dg-1}{1+d}\right\}
 \le y\le\min\left\{\frac{g-1}{1+c},\frac{dg+1}{1+d}\right\},\label{eq:intplus}\\
 y\le0:&\quad \max\left\{\frac{1-g}{1+c},\frac{dg-1}{1-cd}\right\}
 \le y\le\min\left\{0,\frac{dg+1}{1-cd}\right\}.\label{eq:intminus}
\end{align}
All denominators are positive; empty intervals are infeasible. Boundary
equalities \(r+y=1,y-dr=1,r-cy=1,dr-y=1\) fix a free normal at
\(q_3,q_2,q_4,q_5\), respectively. A genuine residual has all inequalities
strict and \(g>1\): if \(g=1\), the first two constraints force \(y=0,r=1\),
already a fixed-normal boundary. Thus both second derivatives are strictly
negative. A nonzero \(y\) in a genuine residual is interior to its branch,
contradicting local minimality. It remains to compare \(y=0\).

Now \(r\ge1\) and \(|d|r\le1\). Set
\begin{equation}\label{eq:center}
 \lambda=\frac{1+r}{2},\quad Y=\frac{2b\lambda}{(1+b)\lambda-a},\quad
 u=(\lambda,0),\quad v=(\lambda(Y-1),Y).
\end{equation}
Then \(Q=\conv\{\pm u,\pm v\}\) contains \(K\): \(e_1\in[-u,u]\), and
\[
 e_2=(1-1/Y)(-u)+(1/Y)v,\qquad
 (a,b)=(1-b/Y)u+(b/Y)v.
\]
The segment coefficients belong to \([0,1]\). Indeed, for \(b\ne1\),
\(\lambda\le r\le a/|1-b|\), implying \(Y\ge\max(1,b)\) and
\(0\le v_x/v_y\le a/b\). For \(b=1\), directly
\(Y=2\lambda/(2\lambda-a)>1\) and \(v_x/v_y=a/2\).
Thus \(N_K(u)=\lambda\), \(N_K(v)=dv_x+v_y\), also for \(d<0\), and
\begin{equation}\label{eq:Qcost}
 \Phi_K(Q)=2\left[\lambda+
 \frac{2b\lambda(1+d\lambda)}{(1+b)\lambda-a}-d\lambda\right].
\end{equation}
For \(T=1+r+F(r,0)+H(r,0)\), subtraction gives
\begin{equation}\label{eq:square}
 T-\Phi_K(Q)=\frac{b(b-1)^2(r-1)^2(r+1)^2}
 {a(r+b-a)(br+1-a)((1+b)(r+1)-2a)}\ge0.
\end{equation}
All denominator factors are positive by \(|a-b|<1\), \(r\ge1\).
The centered enclosure is no more expensive than this residual.

\subsection{Alternating contacts and harmonic centering}\label{sec:alternating}
Write the four normals as \((1,t),(s,1),(-1,-u),(-v,-1)\), with
\(t,u\in[-1,c]\), \(s,v\in[-1,d]\). Put
\[
 x=\frac{1+t}{1-t},\ X=\frac{1+u}{1-u},\ y=\frac{1+s}{1-s},\
 Y=\frac{1+v}{1-v},\ C=\frac{1+c}{1-c},\ D=\frac{1+d}{1-d}.
\]
The closed supporting-edge rectangle is \(x,X\in[0,C]\), \(y,Y\in[0,D]\).
A genuine no-fixed residual lies strictly inside it. Define
\[
 A(x,y)=\frac{\max\{(C-x)/(C+1),(D-y)/(D+1)\}}{x+y},\qquad
 h(x,y)=\frac{xy}{x+y}.
\]
The exact cost is
\begin{equation}\label{eq:alternatingcost}
 4+2\{A(x,y)+A(X,Y)+h(X,y)+h(x,Y)\}.
\end{equation}
To identify every active facet, denote consecutive-normal intersections
by \(p_{01},p_{12},p_{23},p_{30}\). For
\[
 p_{01}=\left(\frac{y+1}{x+y},\frac{x+1}{x+y}\right),
\]
both coordinates are positive, and direct evaluation gives
\[
 q_1\cdot p_{01}=1+\frac{2(C-x)}{(C+1)(x+y)},\qquad
 q_2\cdot p_{01}=1+\frac{2(D-y)}{(D+1)(x+y)}.
\]
They are at least one, whereas
\(\lvert q_0\cdot p_{01}\rvert=|y-x|/(x+y)<1\), \(q_3=-q_0\),
\(q_4=-q_1\), and \(q_5=-q_2\). Thus the active vertex is \(q_1\) or \(q_2\),
explaining the maximum in \(A\). The opposite intersection is
\(p_{23}=-((Y+1)/(X+Y),(X+1)/(X+Y))\); its active vertices are
\(q_4\) or \(q_5\), giving \(1+2A(X,Y)\).
The remaining intersections are
\[
 p_{12}=\left(-\frac{X(y+1)}{X+y},\frac{y(X+1)}{X+y}\right),\qquad
 p_{30}=\left(\frac{x(Y+1)}{x+Y},-\frac{Y(x+1)}{x+Y}\right).
\]
Their coordinates have opposite signs. Consequently \(q_3=(-1,1)\)
is active at \(p_{12}\), giving \(1+2h(X,y)\), and \(q_0=(1,-1)\)
is active at \(p_{30}\), giving \(1+2h(x,Y)\).
These are formulas for bounded irredundant configurations, with positive
denominators. Singular boundary points are considered only through admissible
limits. At \(x=y=0\) or \(X=Y=0\), an adjacent antipodal pair is unbounded
and its \(A\)-term diverges; a zero cross denominator gives coincident normals,
handled by Section~\ref{sec:limits}.

Hold \(z=x+y\) fixed. On either side of the \emph{hinge} where the two
members defining \(A\) agree, \(A\) is affine, while
\[
 \frac{d^2}{dx^2}\{h(X,z-x)+h(x,Y)\}
 =-\frac{2X^2}{(X+z-x)^3}-\frac{2Y^2}{(x+Y)^3}<0.
\]
An interior local minimum must lie on the hinge. Apply the same argument to
\(X,Y\) with \(x,y\) fixed. Both pairs satisfy
\begin{equation}\label{eq:hinge}
 y=kx+\ell,\quad Y=kX+\ell,\quad
 k=\frac{D+1}{C+1}>0,\quad \ell=\frac{D-C}{C+1}=k-1.
\end{equation}
Let \(z_1=x+y>0\), \(z_2=X+Y>0\), \(Z=z_1+z_2\), and take
\[
 R=\frac{2z_1z_2}{Z},\qquad x_* =\frac{R-\ell}{1+k},\quad y_*=kx_*+\ell.
\]
The harmonic mean \(R\) is between \(z_1,z_2\), so the centered pair stays
in the same feasible hinge interval. On that hinge,
\[
 A(x,y)=\frac{C+D}{(C+D+2)(x+y)}-\frac1{C+D+2}.
\]
Since \(1/z_1+1/z_2=2/R\), the sum of the two \(A\)-terms is unchanged by
centering. Set
\[
 L_0=\ell+(k-1)R/2,\quad D_{\rm cross}=kZ+(k-1)^2R/2,\quad
 D_{\rm center}=R(k+1)^2/2.
\]
Direct expansion gives
\begin{equation}\label{eq:harmonic}
 h(x,Y)+h(X,y)-2h(x_*,y_*)=
 \frac{L_0^2k(Z-2R)}{D_{\rm center}D_{\rm cross}}\ge0,
 \qquad Z-2R=\frac{(z_1-z_2)^2}{Z}.
\end{equation}
The denominators are positive. Converting back with
\(t_*=(x_*-1)/(x_*+1)\), \(s_*=(y_*-1)/(y_*+1)\) gives the centered
supporting normals \(\pm(1,t_*),\pm(s_*,1)\) in the same edge domains.
Their enclosure costs no more. All residual quadrilaterals are excluded.

\section{Pentagons and completion of the equality theorem}\label{sec:pentagon}
A residual pentagon uses five of the six facet normals of \(K\). Four
vertices are vertices of \(K\); the fifth has gauge \(M\), one of
\eqref{eq:M} after relabeling. Its cost is \(4+M\). The centered strip
enclosure using the two normals neighboring the omitted normal costs \(2+2M\).
If \(M\le2\), then \(4+M\ge2+2M\ge W\); if \(M\ge2\), then
\(4+M\ge6\ge W\).

Every residual type is excluded from a global minimum below \(W\), giving
\(V\ge W\). The reverse inequality follows from the competitor classes.
Finally \(W\) is attained: a bounded-cost sequence of pairs \((u,v)\) has
a convergent subsequence, convex-hull containment is closed, and its limiting
vectors remain independent because \(K\) has nonempty interior. This proves
Theorem~\ref{thm:equality}, including attainment.

\section{The sharp hexagon bound}\label{sec:sharp}
Here use a different normalization. Choose two antipodal vertex pairs with
maximal absolute determinant and send them to the coordinate pairs. Orient
the third as \((a,b)\) in the positive cone. Maximality and extremality give
\(a,b\le1\), \(a+b>1\); interchange the basis so that \(0<a\le b\le1\).

Here we use the centered construction \eqref{eq:center} directly. Its
containment requires only \(\lambda(1-b)\le a\), not feasibility of the
auxiliary residual parameter \(r=2\lambda-1\). It is therefore feasible for
\(1\le\lambda\le a/(1-b)\), with no upper bound if \(b=1\). Denote
cost \eqref{eq:Qcost} by \(F_{ab}(\lambda)\), where \(d=(1-b)/a\). Then
\begin{equation}\label{eq:upper}
 F_{ab}(\lambda)-F_{11}(\lambda)=
 -\frac{2\lambda\{a(1+b-2a)+(1-b)^2(2\lambda^2-\lambda)\}}
 {a(2\lambda-1)((1+b)\lambda-a)}\le0.
\end{equation}
The bracket is nonnegative since \(1+b-2a=(1-a)+(b-a)\ge0\), and vanishes
only at \(a=b=1\). If \(\lambda_0=(1+\sqrt2)/2\) is feasible, then
\(F_{11}(\lambda_0)=\Cstar\), strictly improved for every other shape.
If \(\lambda_0>a/(1-b)\), choose the feasible endpoint
\(\lambda=a/(1-b)<\lambda_0\); here \(v=e_2\), so
\(W\le2(\lambda+1)<3+\sqrt2<\Cstar\).

\begin{lemma}\label{lem:H}
For \(H=\conv\{\pm e_1,\pm e_2,\pm(e_1+e_2)\}\), one has \(W(H)=\Cstar\).
\end{lemma}
\begin{proof}
Its gauge is \(N_H(x,y)=\max(|x|,|y|,|x-y|)\). First tighten a centered
enclosing quadrilateral to supporting strips. For fixed directions its cost
is \(2\{N_H(h_1u+h_2v)+N_H(h_1u-h_2v)\}\), separately even and convex
in the halfwidths \(h_1,h_2\), hence nondecreasing for each nonnegative
halfwidth. Tightening cannot increase cost.

The actual linear symmetries of \(H\), generated by coordinate interchange,
\((x,y)\mapsto(x,x-y)\) and simultaneous sign change, permute its three
opposite polar-edge pairs. Sign changes and interchange of strip normals
leave two cases. On the same edge take normals \((1-t,t),(1-s,s)\),
\(0\le t<s\le1\). The vertex-pair gauges are one and \(2/(s-t)\), giving
cost \(2+4/(s-t)\ge6\).

For different edge pairs take \((1-t,t),(-s,1)\), \(0\le t,s\le1\),
and set \(u=1-s\), \(v=t\). The two gauges are
\[
 \frac{2-u-v}{1-uv},\qquad \frac{1+\max(u,v)}{1-uv},\qquad 1-uv>0.
\]
Assume \(u\ge v\). Their doubled sum is at least
\(2(3-v)/(1-v^2)\). Setting \(z=2/(1-v)\ge2\), this becomes
\[
 z+\frac{2z}{z-1}=3+(z-1)+\frac2{z-1}\ge\Cstar.
\]
Equality is feasible at \(u=v=3-2\sqrt2\). The earlier construction supplies
the matching upper bound.
\end{proof}
This and Theorem~\ref{thm:equality} prove Theorem~\ref{thm:maximum}, including
its equality classification.

\section{Minimum polygonal complexity}\label{sec:eight}
A full-dimensional centrally symmetric polygon has an even number of actual
vertices, at least four. The four-vertex case is a parallelogram. Normalize
it to \(\conv\{\pm e_1,\pm e_2\}\), with gauge \(|x|+|y|\). Every enclosure
has coordinate ranges at least two in both axes, so its total vertex gauge
is at least four; the diamond itself attains four as a centered quadrilateral.
Theorem~\ref{thm:equality} excludes six-vertex bodies.

At eight vertices use the exact octagon from \cite{SB},
\[
 K_0=\conv\{\pm(1,0),\ \pm(4/5,4/5),\ \pm(0,1),\ \pm(-4/5,3/5)\}.
\]
Its enclosure and global centered certificate give
\[
 V(K_0)\le\frac{49115}{9016}<\frac{109}{20}\le W(K_0),\qquad
 \frac{109}{20}-\frac{49115}{9016}=\frac{111}{45080}>0.
\]
The support guide locates the imported \texttt{PROOF\_R2.md}, Sections 3--5, whose continuous-to-finite reduction and exact certificate prove the centered lower bound; a sampled
search is not its basis. The stronger exact centered value is unnecessary
here. This proves Corollary~\ref{cor:eight}, whose count concerns the body,
not its enclosing competitor.